\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Alexandr Martinevski},pdftitle={CF Dependence P15},pdfsubject={DOI: 10.5281/zenodo.23355701},pdfkeywords={CF Dependence, P15, 10.5281/zenodo.23355701}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\TV}{\operatorname{TV}}

\newcommand{\Lan}{\mathfrak L}
\newcommand{\Str}{\mathfrak S}
\newcommand{\Int}{\mathcal I}
\newcommand{\Eq}{\mathcal E_4}
\newcommand{\toppi}{\hat 1}
\newcommand{\varnorm}[1]{\left\|#1\right\|_{\mathrm{var}}}
\title[Partition interactions and binary rigidity]{Partition interactions and sharp binary rigidity}
\author{Alexandr Martinevski}
\address{Independent Researcher, Lithuania}
\email{math@a-martinevski.com}
\thanks{ORCID: 0009-0000-4230-4414.}
\thanks{Zenodo DOI: \href{https://doi.org/10.5281/zenodo.23355701}{10.5281/zenodo.23355701}.}
\date{13 October 2026}
\begin{document}
\maketitle
\begin{abstract}
A partition interaction is a signed measure, and the choice of that
measure matters before any norm or Fourier observation is applied.
We first bound the difference between normalized partition interactions
by defects of proper marginals. This identifies their common pure
stratum while distinguishing coincidence of all operators from
coincidence of one particular pair. At order four, the difference
between the Lancaster and Streitberg measures is a sum of three products
of pairwise defects. For four balanced signs the Fourier norm of the
Streitberg interaction equals the magnitude of the joint cumulant.
A short second-moment argument gives its sharp bound two and the eight
common-sign equality laws. The relative-sign distribution gives exactly
the total variation distance to this entire equality family. An exact
local expansion then proves that the optimal leading stability
coefficient is one quarter. An explicit family shows why this leading
coefficient is not a global linear bound. The classical partition
identities provide the framework; the quantitative conclusions concern
the extremal geometry of balanced four-sign laws.
\end{abstract}

\section{The operator must be fixed before the extremal problem}
\label{sec:introduction}
For a joint law $P$, the signed measure $P-\bigotimes_iP_i$ detects
failure of mutual independence. A higher-order interaction operator
may deliberately remove lower-order dependence instead. These are
different objectives: vanishing of one interaction need not imply
mutual independence, and two operators can have different extremizers.
The Lancaster and Streitberg measures are a classical example
\cite{Streitberg,Sejdinovic}. The distinction begins at order four:
independence between two dependent pairs annihilates the Streitberg
measure but need not annihilate the Lancaster measure.

Our route from this distinction to stability has three steps.
First, proper-marginal defects control how far normalized operators
are from their common value on the pure highest-order stratum.
Second, we isolate the first operator-specific correction at order
four. Third, for balanced signs, a relative-sign representation turns
near extremality into concentration on one of eight patterns.
The final task is metric, not merely algebraic: concentration of the
relative signs must be related to distance of the original law from
\emph{all} equality laws, without assuming central symmetry of $P$.

The principal quantitative conclusion is as follows. For balanced
$X_1,\ldots,X_4\in\{-1,1\}$, let $\kappa_4$ be their joint cumulant,
let $\Eq$ be the family of common fair-sign laws, and set
\[
 t(P)=\inf_{Q\in\Eq}\TV(P,Q),\qquad
 \Delta(P)=2-|\kappa_4(P)|.
\]
We prove $|\kappa_4|\le2$, characterize equality, and establish
\begin{equation}\label{eq:intro-limit}
 \lim_{h\downarrow0}\sup_{\substack{P\text{ balanced}\\0<\Delta(P)\le h}}
 \frac{t(P)}{\Delta(P)}=\frac14.
\end{equation}
The limit is uniform over all balanced laws, including those without
central symmetry. It does not assert $t\le\Delta/4$ globally.
Theorem~\ref{thm:local} gives the expansion and an explicit obstruction
to that stronger assertion.

\paragraph{Relation to existing interaction theory.}
Streitberg's correction of Lancaster's interaction and its partition
coefficients are established background \cite{Streitberg}.
Sejdinovic, Gretton and Bergsma explain the distinction from total
independence and develop kernel tests for three-variable interaction
\cite[Sections~2 and~4.3]{Sejdinovic}. The combinatorial identities of
joint cumulants are treated in \cite{Ahlbach}. Guella develops a wider
class of symmetric partition-lattice interactions, including
identifiability of partition products and vanishing under
factorization \cite{Guella}. Information measures obtained by applying
divergences on lattices \cite{Liu} are not the signed measures or the
total variation distance considered here. We use the classical
operator framework explicitly and give direct proofs of the
quantitative estimates required for our extremal problem.
The partition-lattice and kernel-operator formulations are closely related to
Liu--Peach--Mediano--Barahona~\cite{Liu2023}; the moment--cumulant
relations are classical~\cite{Speed1983,McCullagh1987}. The specific results below concern sharp binary
extremizers and their quantitative rigidity, not a new definition of
Lancaster or Streitberg interaction.

\section{Proper marginals and quantitative operator coincidence}
\label{sec:operators}
Let $d\ge2$ and let $P$ be a probability measure on a finite product of
measurable spaces $\Omega_i$. For nonempty $B\subseteq[d]$, let $P_B$
be its marginal and $Q_B=\bigotimes_{i\in B}P_i$. Write
$Q=Q_{[d]}$. Every partition $\pi$ of $[d]$ defines
$P_\pi=\bigotimes_{B\in\pi}P_B$, with the coordinates placed in their
original order. The one-block partition is $\toppi=\{[d]\}$.
A normalized partition operator is
\begin{equation}\label{eq:normalized}
 \Int_c(P)=\sum_{\pi\in\Pi_d}c_\pi P_\pi,
 \qquad c_{\toppi}=1,\qquad \sum_\pi c_\pi=0,
 \qquad c_\pi\in\R.
\end{equation}
We use the variation norm $\varnorm{\nu}=|\nu|(\Omega)$ for signed
measures. For probability measures,
\begin{equation}\label{eq:TVconvention}
 \TV(P_1,P_2)=\tfrac12\varnorm{P_1-P_2}.
\end{equation}
A signed interaction itself is not a probability measure.

The two operators of interest are
\begin{align}
 \Lan_d(P)&=\sum_{S\subseteq[d]}(-1)^{d-|S|}
                    P_S\otimes Q_{S^c},\label{eq:Lancaster}\\
 \Str_d(P)&=\sum_{\pi\in\Pi_d}(-1)^{|\pi|-1}(|\pi|-1)!P_\pi.
                    \label{eq:Streitberg}
\end{align}
In~\eqref{eq:Lancaster}, $P_\varnothing=1$ and products are reordered
canonically. This finite sum defines the measure without needing a
Banach-valued expectation of random Dirac measures. For bounded
measurable $f_i$ it gives
\begin{equation}\label{eq:centered-probe}
 \int\prod_i f_i\,d\Lan_d(P)
       =\E\prod_i\bigl(f_i(X_i)-\E f_i(X_i)\bigr).
\end{equation}
The corresponding integral against $\Str_d$ is the joint cumulant
of $f_1(X_1),\ldots,f_d(X_d)$. Its coefficients sum to zero for
$d\ge2$ \cite[Theorem~1]{Ahlbach}; hence both operators satisfy
\eqref{eq:normalized}. For real-valued coordinates we write
$\widehat\nu(t)=\int e^{i\sum_jt_jx_j}\,d\nu(x)$.

The \emph{pure highest-order stratum} consists of laws satisfying
$P_B=Q_B$ for every nonempty proper $B\subsetneq[d]$. This means
independence of \emph{every} proper subfamily, not just pairwise
independence. Define its intrinsic defects by
\[
 \delta_B(P)=\varnorm{P_B-Q_B}.
\]
A nontrivial partition uses only proper blocks, so its distance from
$Q$ can be estimated without knowing the full interaction.

\begin{theorem}[Quantitative coincidence and its quantifier]
\label{thm:nearpure}
For every normalized $c$ and every law $P$,
\begin{align}
 \varnorm{\Int_c(P)-(P-Q)}
 &\le\sum_{\pi\ne\toppi}|c_\pi|\sum_{B\in\pi}\delta_B(P),
                                      \label{eq:near-pure}\\
 \varnorm{\Int_c(P)-\Int_b(P)}
 &\le\sum_{\pi\ne\toppi}|c_\pi-b_\pi|\sum_{B\in\pi}\delta_B(P)
                                      \label{eq:two-operators}
\end{align}
for any second normalized family $b$. Moreover,
\begin{equation}\label{eq:all-operators-iff}
 P\text{ is pure}
 \quad\Longleftrightarrow\quad
 \Int_c(P)=P-Q\text{ for every normalized }c.
\end{equation}
The norm estimates also control bounded linear probes, with their
supremum norm as a factor. Their displayed coefficients are sufficient;
global optimality of these coefficients is not asserted.
\end{theorem}
\begin{proof}
For $\pi=\{B_1,\ldots,B_k\}\ne\toppi$, replacing its block laws one
at a time gives a telescoping sum of tensors containing one
$P_{B_j}-Q_{B_j}$ and probability measures in every other factor.
Their variation norms are $\delta_{B_j}$, whence
$\varnorm{P_\pi-Q}\le\sum_{B\in\pi}\delta_B$.
The normalization gives the exact identity
\[
 \Int_c(P)-(P-Q)=\sum_{\pi\ne\toppi}c_\pi(P_\pi-Q).
\]
Triangle inequality proves~\eqref{eq:near-pure}; subtraction of two
normalized coefficient families proves~\eqref{eq:two-operators}.
On the pure stratum all $\delta_B$ vanish. Conversely, fix a proper
$B$ of size at least two, and choose the partition consisting of $B$
and singleton blocks outside $B$. Taking $c_{\toppi}=1,c_\pi=-1$ and
all other coefficients zero in~\eqref{eq:all-operators-iff} gives
$P_\pi=Q$. Its marginal on $B$ gives $P_B=Q_B$. Singleton blocks
already have zero defect. For $d=2$ these are the only proper blocks,
so the same conclusion is automatic. Finally,
$|\int f\,d\nu|\le\|f\|_\infty\varnorm{\nu}$.
\end{proof}

The universal quantifier is essential. For the particular operator
with $\Int_c(P)=P-Q$ for every $P$, the identity is trivial and its bound above
is zero because it uses only singleton defects. Equality for one
operator does not identify the pure stratum. Nor does equality of the
Lancaster and Streitberg operators: for $d=2,3$ they agree for every
law, as is clear from their expansions \cite[Section~2]{Sejdinovic}.

\begin{corollary}[The pure-stratum Fourier ceiling]\label{cor:pure-ceiling}
For a pure law and measurable probes $|f_i|=1$,
\begin{equation}\label{eq:pure-ceiling}
 \left|\int\prod_i f_i\,d\Int_c(P)\right|\le1.
\end{equation}
For each $d\ge2$ the constant is attained by real sign variables and
Fourier probes. Equal operators on this stratum also have equal
images under any fixed common linear map and equal values of any
well-defined functional of that same signed measure.
\end{corollary}
\begin{proof}
Split $[d]$ into two nonempty proper sets $A,B$. Put
$U=\prod_{i\in A}f_i(X_i)$ and $V=\prod_{i\in B}f_i(X_i)$.
Purity makes $\E U\,\E V=\prod_i\E f_i(X_i)$. Thus the integral is
a bilinear covariance, whose absolute value is at most
$\sqrt{(1-|\E U|^2)(1-|\E V|^2)}\le1$ by Cauchy--Schwarz.
For attainment take independent fair signs $X_1,\ldots,X_{d-1}$
and set $X_d=\prod_{i<d}X_i$. Every proper marginal is a product,
while $\prod_iX_i=1$ and $\E X_i=0$. At $t_i=\pi/2$ the modulus
of the Fourier coefficient is one. The final statement follows from
equality of the input signed measures, not from a separate theorem
about the downstream functional.
\end{proof}

\section{Why the fourth order distinguishes the operators}
\label{sec:factorization}
The first correction has a simple probabilistic meaning. Set
$C_{ij}=P_{ij}-P_i\otimes P_j$. A product $C_{ij}\otimes C_{kl}$
records the interaction of two disjoint pairs, which Lancaster may
retain but Streitberg removes.

\begin{proposition}[The fourth-order correction]\label{prop:fourth-bridge}
With each tensor returned to the original coordinate order,
\begin{equation}\label{eq:fourth-bridge}
 \Str_4(P)=\Lan_4(P)-C_{12}\otimes C_{34}
                      -C_{13}\otimes C_{24}
                      -C_{14}\otimes C_{23}.
\end{equation}
Consequently,
\begin{equation}\label{eq:pair-defect}
 \varnorm{\Str_4(P)-\Lan_4(P)}
 \le \delta_{12}\delta_{34}
       +\delta_{13}\delta_{24}+\delta_{14}\delta_{23}.
\end{equation}
\end{proposition}
\begin{proof}
Group the terms in~\eqref{eq:Lancaster} and~\eqref{eq:Streitberg}
by block sizes. The one-block and triple--singleton terms agree.
Their difference consists of minus the three pair--pair products,
plus the six pair--singleton--singleton products, and minus $3Q$.
These are exactly the three expanded products on the right of
\eqref{eq:fourth-bridge}. The norm inequality follows from triangle
inequality and multiplicativity of variation norm under tensor
products of finite signed measures.
\end{proof}

This elementary specialization of the classical cumulant expansion
\cite{Streitberg,Ahlbach} provides a quadratic bound in the pairwise
defects. In particular, pairwise independence already implies
$\Str_4=\Lan_4$, but it need not make the law pure: the product of a
three-sign parity law and an independent fourth fair sign is a
counterexample to that converse.

\begin{proposition}[Independent blocks]\label{prop:block}
Let $\rho=\{B_1,\ldots,B_k\}$, $k\ge2$, and suppose
$P=\bigotimes_rP_{B_r}$. Then
\begin{equation}\label{eq:block-laws}
 \Lan_d(P)=\bigotimes_r\Lan_{|B_r|}(P_{B_r}),
 \qquad \Str_d(P)=0,
\end{equation}
where $\Lan_1=0$. If all blocks have size at least two, there is a
finite real-valued example of this factorization with a Lancaster
Fourier coefficient of modulus one.
\end{proposition}
\begin{proof}
Apply~\eqref{eq:centered-probe} to product test functions. Independence
across the blocks factors the expectation into the blockwise centered
products, proving the Lancaster identity on rectangles and hence as
signed measures. The Streitberg integral is a joint cumulant. It
vanishes when its arguments split into two independent nonempty
families \cite[Theorem~3]{Ahlbach}. Applying this to indicators proves
the second identity as a measure identity. A singleton factor gives
$\Lan_1=0$ as stated.

For the example choose independent integers $J_r$ uniform on
$\{0,\ldots,m_r-1\}$, where $m_r=|B_r|\ge2$, and put
$X_i=2\pi J_r/m_r$ for $i\in B_r$. At frequency $t_i=1$,
$Z_r=e^{2\pi iJ_r/m_r}$ has mean zero and $Z_r^{m_r}=1$.
Thus~\eqref{eq:centered-probe} gives
$\widehat{\Lan_d(P)}(1,\ldots,1)=\prod_r\E Z_r^{m_r}=1$,
whereas $\Str_d(P)=0$.
\end{proof}

The block-vanishing distinction is the classical reason for
Streitberg's correction \cite{Streitberg,Sejdinovic}.
There is a different product operation that should not be confused
with it. For independent vectors $X\sim P$ and $Y\sim R$, the
\emph{paired-coordinate law} $P\boxtimes R$ is the law of
$((X_i,Y_i))_{i=1}^d$. Tensor products below are understood after the
natural reordering of these coordinates.

\begin{proposition}[Diagonal, not multiplicative, tensorization]
\label{prop:paired}
For any real coefficient family $c$, normalized or not,
\begin{equation}\label{eq:diagonal}
 \Int_c(P\boxtimes R)=\sum_\pi c_\pi P_\pi\otimes R_\pi.
\end{equation}
If both copies have coordinate spaces containing at least $d$
measurably distinct points, multiplicativity
$\Int_c(P\boxtimes R)=\Int_c(P)\otimes\Int_c(R)$ for every $P,R$
holds exactly when either $c=0$ or one coefficient is $1$ and all
others are zero. In particular no normalized operator is universally
multiplicative. The failure for normalized operators already occurs
on binary coordinate spaces.
\end{proposition}
\begin{proof}
Independence of the copies gives
$(P\boxtimes R)_\pi=P_\pi\otimes R_\pi$, proving~\eqref{eq:diagonal}.
For the classification use the existence of laws whose partition
products are linearly independent \cite[Lemma~3.5]{Guella}, with the
stated cardinality condition. Choose such a law for each copy; their
tensor products are linearly independent as well. Comparing
coefficients gives $c_\pi c_\sigma=0$ for $\pi\ne\sigma$ and
$c_\pi^2=c_\pi$. These relations are also plainly sufficient.

A separate binary example avoids any alphabet-size issue for the
normalized case. Relative to the uniform laws $U_d$ on $\{-1,1\}^d$,
put
\[
 dP_\theta/dU_d=1+\theta\chi(x),\qquad
 dR_\eta/dU_d=1+\eta\chi(y),\qquad
 \chi(x)=\prod_i x_i,\quad 0<|\theta|,|\eta|\le1.
\]
Both laws, and their paired-coordinate product, have independent
proper marginals. Hence the densities of the two sides are
\begin{align*}
 \frac{d\Int_c(P_\theta\boxtimes R_\eta)}{d(U_d\otimes U_d)}
     &=\theta\chi(x)+\eta\chi(y)+\theta\eta\chi(x)\chi(y),\\
 \frac{d(\Int_c(P_\theta)\otimes\Int_c(R_\eta))}{d(U_d\otimes U_d)}
     &=\theta\eta\chi(x)\chi(y).
\end{align*}
Their difference is nonzero, for example after integration over $y$.
\end{proof}

This is a statement about signed partition operators. It does not
classify product laws for mutual information, maximal correlation,
or other scalar dependence functionals.

\section{The sharp fourth cumulant and its equality laws}
\label{sec:sharp}
Let $X_1,\ldots,X_4\in\{-1,1\}$ and $\E X_i=0$.
The fourth joint cumulant is
\begin{equation}\label{eq:kappa}
 \kappa_4(P)=\E X_1X_2X_3X_4
 -\E X_1X_2\E X_3X_4-\E X_1X_3\E X_2X_4
 -\E X_1X_4\E X_2X_3.
\end{equation}
For $s=(s_2,s_3,s_4)\in\{-1,1\}^3$, let $Q_s$ be the law of
$(\varepsilon,s_2\varepsilon,s_3\varepsilon,s_4\varepsilon)$,
where $\varepsilon$ is a fair sign. Define $\Eq=\{Q_s:s\in\{-1,1\}^3\}$.
Balance means only that each one-dimensional marginal is fair;
neither independence nor central symmetry of the joint law is assumed.

\begin{theorem}[Sharp balanced four-sign interaction]\label{thm:sharp}
For every balanced four-sign law,
\begin{equation}\label{eq:sharp}
 |\kappa_4(P)|\le2,
 \qquad |\kappa_4(P)|=2\ \Longleftrightarrow\ P\in\Eq.
\end{equation}
Moreover
\begin{equation}\label{eq:binary-Fourier}
 \Str_4(P)(\{x\})=\frac{\kappa_4(P)}{16}\prod_{i=1}^4x_i,
 \quad \widehat{\Str_4(P)}(t)=\kappa_4(P)\prod_i\sin t_i.
\end{equation}
In particular its variation norm and its Fourier supremum both equal
$|\kappa_4(P)|$.
\end{theorem}
\begin{proof}
For balanced signs $P_i(\{x_i\})=1/2$ and
$\delta_{X_i}(\{x_i\})-1/2=x_iX_i/2$. Thus
$\Lan_4(P)(\{x\})=\E(\prod_iX_i)\prod_i x_i/16$.
Similarly $C_{ij}(\{(x_i,x_j)\})=\E(X_iX_j)x_ix_j/4$.
Proposition~\ref{prop:fourth-bridge} gives the first equality in
\eqref{eq:binary-Fourier}. Since
$\sum_{x_i=\pm1}x_ie^{it_ix_i}=2i\sin t_i$ and $i^4=1$,
the Fourier and variation statements follow.

To prove the bound, remove the common sign by setting
\[
 A=X_1X_2,\quad B=X_1X_3,\quad C=X_1X_4,
 \qquad a=\E A,\ b=\E B,\ c=\E C.
\]
The complementary pairs are $X_3X_4=BC$, $X_2X_4=AC$,
$X_2X_3=AB$. Consequently, with $W=ABC$ and
$S=1-aA-bB-cC$,
\begin{align}
 \kappa_4&=\E(WS),\quad W^2=1,\label{eq:relative-cumulant}\\
 |\kappa_4|^2&\le\E S^2
 =1-a^2-b^2-c^2+2ab\E AB+2ac\E AC+2bc\E BC
 \le1+a^2+b^2+c^2\le4.\label{eq:short-chain}
\end{align}
The middle inequality is the sum of
$2ab\E AB\le2|ab|\le a^2+b^2$ and its two analogues.
If $|\kappa_4|=2$, then~\eqref{eq:short-chain} forces
$|a|=|b|=|c|=1$. Thus $(A,B,C)=s$ almost surely.
All four variables are fixed signs times $X_1$, which is fair;
hence $P=Q_s$. Conversely, substitution gives
$\kappa_4(Q_s)=-2s_2s_3s_4$.
\end{proof}

The sharp coefficient two concerns $\Str_4$, not the full dependence
measure $P-Q$. The pure parity law has coefficient one, whereas the
common-sign equality laws lie outside the pure stratum. The chosen
operator and the permitted marginal dependence must therefore be
specified before comparing extremal constants.

\section{Exact distance and the optimal local stability coefficient}
\label{sec:stability}
The three relative signs label the antipodal pairs supporting the
laws in $\Eq$. Their distribution loses information about the split
of mass between the two points of each pair. Balance supplies exactly
the missing constraint needed for the distance calculation.

\begin{proposition}[Distance to the entire equality family]
\label{prop:TV}
Assume the sign law is balanced, i.e. $\Prob(X_j=1)=1/2$
for $j=1,2,3,4$. Write
$q_s=\Prob((X_1X_2,X_1X_3,X_1X_4)=s)$ and
$t(P)=\inf_{Q\in\Eq}\TV(P,Q)$. Then
\begin{equation}\label{eq:TVexact}
 t(P)=1-\max_s q_s,
\end{equation}
and
\begin{equation}\label{eq:TVglobal}
 t(P)\le\min\left\{\frac78,\frac{4-\kappa_4(P)^2}{2}\right\}.
\end{equation}
The second bound is sufficient; its global optimality is not asserted.
\end{proposition}
\begin{proof}
Each of the two atoms of $Q_s$ has $P$-mass at most $1/2$, since
one is in $\{X_1=1\}$ and the other in $\{X_1=-1\}$.
The common mass of $P$ and $Q_s$ is therefore exactly $q_s$.
The overlap formula for total variation proves~\eqref{eq:TVexact}.
There are eight patterns, so $\max_s q_s\ge1/8$.

Choose signs agreeing with $a,b,c$ in~\eqref{eq:short-chain}, with
an arbitrary choice at zero. A union bound gives
\begin{align*}
 t(P)&\le\frac{(1-|a|)+(1-|b|)+(1-|c|)}2\\
 &\le\frac{3-a^2-b^2-c^2}{2}
 \le\frac{4-\kappa_4(P)^2}{2}.
\end{align*}
This proves~\eqref{eq:TVglobal}. No conditional independence of
$X_1$ and $(A,B,C)$ was used.
\end{proof}

The representation~\eqref{eq:TVexact} is not a universal metric
isometry for this projection. For a point mass the relative signs
are deterministic but the distance to their fair two-point law is
$1/2$, not zero. Balance is essential. Conversely, any distribution
of $(A,B,C)$ can be realized by a balanced law by introducing an
independent fair sign $X_1$; this construction has uniform $X_1$ and makes every coordinate balanced.

\begin{theorem}[Exact local expansion and sharp TV coefficient]
\label{thm:local}
Set $\Delta(P)=2-|\kappa_4(P)|$. If $0<t=t(P)<1/4$, then
there are $\omega\in[0,1]$ and $T\in[0,12]$, determined by the
relative-sign law, such that
\begin{equation}\label{eq:local-expansion}
 \Delta(P)=4t(1+\omega)-t^2T.
\end{equation}
In particular
\begin{equation}\label{eq:local-bounds}
 4t-12t^2\le\Delta(P)\le8t,
 \qquad
 \lim_{h\downarrow0}
 \sup_{\substack{P\text{ balanced}\\0<\Delta(P)\le h}}
 \frac{t(P)}{\Delta(P)}=\frac14.
\end{equation}
The coefficient is sharp after minimizing over all eight equality
laws. It is not a globally valid linear coefficient.
\end{theorem}
\begin{proof}
Choose a pattern of mass $1-t$, and change the fixed signs of
$X_2,X_3,X_4$ to send it to $(1,1,1)$. This multiplies $\kappa_4$
by a sign and leaves $|\kappa_4|$, $t$ and balance unchanged.
Write the resulting relative-sign law as
\[
 q=(1-t)\delta_{(1,1,1)}+tR,
\]
where $R$ is supported on the remaining patterns. Let
\begin{gather*}
 a_R=\E_RA-1,\quad b_R=\E_RB-1,\quad c_R=\E_RC-1,\\
 u_R=\E_RAB-1,\quad v_R=\E_RAC-1,\quad w_R=\E_RBC-1.
\end{gather*}
All six numbers lie in $[-2,0]$. Expanding the relative form of
\eqref{eq:kappa} gives
\begin{equation}\label{eq:expanded-kappa}
 \kappa'_4=-2+tD-t^2T,
 \qquad T=a_Rw_R+b_Rv_R+c_Ru_R\in[0,12],
\end{equation}
where
\[
 D=\E_R H(A,B,C),\qquad
 H(A,B,C)=ABC-A-B-C-AB-AC-BC+5.
\]
If $N_-$ denotes the number of negative relative signs, the exact
identity
\begin{equation}\label{eq:negative-count}
 H/4=N_- -2\mathbf1_{\{N_-=3\}}
\end{equation}
follows from $N_-=(3-A-B-C)/2$ and
$\mathbf1_{\{N_-=3\}}=(1-A)(1-B)(1-C)/8$.
On the support of $R$, $N_-\in\{1,2,3\}$, so
$D=4(1+\omega)$ with $\omega=R(N_-=2)$.
This is a sign-count identity, not a classification requiring a
list of seven cases.

Since $\kappa'_4\le-2+8t<0$ for $t<1/4$, we have
$\Delta=2+\kappa'_4$, proving~\eqref{eq:local-expansion} and the
bounds. The radius $1/4$ is obtained from this sign condition;
its maximality is not claimed.

It remains to justify uniformity of the limit over all laws.
Proposition~\ref{prop:TV} gives
\begin{equation}\label{eq:localization}
 t\le2\Delta-\tfrac12\Delta^2\le2\Delta.
\end{equation}
Thus $0<\Delta\le h<1/8$ implies $t<1/4$. From the lower
bound in~\eqref{eq:local-bounds},
\[
 \frac{t}{\Delta}\le\frac1{4-12t}\le\frac1{4-24h}.
\]
This proves the limsup bound. For the matching lower bound, let
$\varepsilon$ be fair, let $Z$ be independent with
$\Prob(Z=-1)=t\in(0,1/2)$, and set
$X_1=X_2=X_3=\varepsilon$, $X_4=Z\varepsilon$.
The two relative-pattern masses are $1-t,t$, and direct evaluation
in~\eqref{eq:relative-cumulant} gives
\begin{equation}\label{eq:one-flip}
 t(P)=t,\qquad \kappa_4=-2+4t,\qquad \Delta=4t.
\end{equation}
Arbitrarily small such $t$ prove the reverse limit inequality.

Finally take $R$ uniform on the three relative patterns with
exactly one negative sign. Then $\omega=0$,
$a_R=b_R=c_R=-2/3$, and $u_R=v_R=w_R=-4/3$, so
\begin{equation}\label{eq:three-flips}
 \Delta=4t-\tfrac83t^2.
\end{equation}
For $0<t<1/4$ the atom of mass $1-t$ is maximal, and this
relative law is realized with an independent fair common sign.
Hence $t/\Delta>1/4$. This disproves the global inequality
$t\le\Delta/4$ without contradicting its sharp local limit.
\end{proof}

The two mechanisms in the proof are different. The second-moment
chain forces the relative-sign distribution near a vertex. The
first-order coefficient at that vertex is then governed by how the
exceptional mass changes the number of relative sign disagreements.
The common sign remains fair because the original marginals are
balanced. No Wasserstein estimate or sample-size bound is implied.

\section{Scope and subsequent questions}\label{sec:scope}
On the pure stratum all normalized operators coincide and their
Fourier ceiling is one. On independent dependent blocks, Lancaster
and Streitberg can differ by a nonzero signed measure. At a
balanced four-sign Streitberg extremizer the ceiling is two, and
near that ceiling the law is close in total variation to one of the
eight antipodal fair pairs. These conclusions concern different
classes and cannot be interchanged merely because the same
Fourier notation is used.

For balanced three-sign laws, $\Lan_3=\Str_3$ observes the triple
moment: its Fourier coefficient is $i^3\E(X_1X_2X_3)\prod_i\sin t_i$.
The total defect $P-\bigotimes_iP_i$ can also detect pair correlations.
For example $(\varepsilon,\varepsilon,\delta)$ with independent
fair signs has zero third interaction but has a total Fourier
defect of modulus one at $(\pi/2,\pi/2,0)$. Consequently a synthesis
problem for the total three-variable defect is not the same problem
as prescribing its highest-order interaction.

The globally best function of $\Delta$ controlling $t(P)$ is not
identified by~\eqref{eq:TVglobal}. Neither the local radius $1/4$
nor its quadratic remainder bound is asserted to be maximal or
optimal. Arbitrary phase alphabets, unbalanced marginals and higher
orders require separate sharp inequalities. In particular this
four-sign result does not settle the supremum of
$|\E\prod_{j=1}^3(Z_j-\E Z_j)|$ for arbitrary unit-circle variables.
We also leave open a broader comparison of tensorization laws for
scalar dependence functionals; Proposition~\ref{prop:paired}
classifies only the stated partition-operator identity.

For constructive work, Corollary~\ref{cor:pure-ceiling} supplies a
single operator-independent constraint on laws whose proper
marginals are fixed to be independent. Constructing a positive law
with prescribed additional moments or several Fourier values
requires a separate realization argument. No such global
realizability theorem, and no statistical confidence guarantee,
is inferred from the deterministic stability bound proved here.

\section*{AI-assisted preparation}
AI-based tools were used for language editing, symbolic and numerical cross-checks, and document organization. The author is solely responsible for the mathematical statements, proofs, attributions, and conclusions. Computational checks are supplementary and do not replace the analytic arguments.

\end{document}